\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[margin=29mm,a4paper]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[bookmarksnumbered,colorlinks,allcolors=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The Kapovich--Millson Saturation Conjecture in Types E6 and E7}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{calc}[thm]{Calculation}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nn}{\mathbb Z_{\ge0}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\wt}{\operatorname{Wt}}
\newcommand{\T}{\mathcal T}
\newcommand{\Ca}{\mathcal C}
\newcommand{\HB}{\operatorname{Hilb}}
\newcommand{\N}{\mathcal N}
\title{\vspace{-1em}\bfseries The Kapovich--Millson Saturation Conjecture\\[2pt]
in Types \texorpdfstring{$E_6$ and $E_7$}{E6 and E7}}
\author{Dongzhe Zheng}
\date{}
\hypersetup{pdfauthor={Dongzhe Zheng}}
\begin{document}
\maketitle
\vspace{-1.55em}

\begin{abstract}
We prove the three-weight saturation conjecture of Kapovich and
Millson (2005) in types $E_6$ and $E_7$. If three dominant integral
weights sum to an element of the root lattice and their tensor product
has a nonzero invariant after a common positive integral dilation,
then it has one at the original weights. Assuming the saturation
theorem for even spin groups announced in a preprint, we obtain
three-weight saturation for all connected simply laced complex
semisimple groups with no factor of type $E_8$. The proof is
computer-assisted. In type $E_6$ we determine the Hilbert basis
in the lattice prescribed by the central character. In type $E_7$
we subtract the same fraction of a fundamental weight from two
of the three weights until we reach a regular facet. The coefficients
of the distinguished rays of that facet then restrict the integral
points that can be indecomposable. We deduce saturation for restriction
to every Levi subgroup, retaining the full center. In type $E_8$ the
result gives saturation on the regular facets associated with nodes
$2$ through $8$. The remaining regular facets reduce to type $D_7$.
\end{abstract}

\section{Introduction}

Horn's problem asks which triples of weakly decreasing real sequences
occur as the eigenvalues of two Hermitian matrices and their sum.
In 1962 Horn proposed a recursive list of inequalities for these
triples \cite{horn}. The
representation-theoretic question about the same three sequences
has an extra feature. When the entries are integers, the sequences
are highest weights of $\mathrm{GL}_n(\C)$, and one can ask whether
the third representation occurs in the tensor product of the first two.

Klyachko's work \cite{kly} identified the spectral condition for
integral triples with occurrence after multiplying all three weights
by some positive integer. The saturation theorem of Knutson and Tao
\cite{kt} removes this multiplier. Their honeycomb model exhibits the
difficulty particularly well. A feasible system of rational
inequalities has to supply an \emph{integral} honeycomb with the
prescribed boundary. In other Lie types one must first specify the
lattice in which to ask this question.

Let $G$ be a simply connected simple complex algebraic group. Fix a
maximal torus and a Borel subgroup containing it. Write $P$ for the
weight lattice, $P_+$ for its dominant weights, and $Q$ for the root
lattice. We number the simple roots as in Bourbaki and write $\omega_i$ for the corresponding fundamental weights. Let $V_\lambda$ be the irreducible $G$-module of highest
weight $\lambda\in P_+$. For a triple $x=(\lambda_1,\lambda_2,\lambda_3)$ of dominant weights set
\[
 \N(x)=\dim (V_{\lambda_1}\otimes V_{\lambda_2}\otimes
 V_{\lambda_3})^G,\qquad
 \Lambda=\{(\lambda_1,\lambda_2,\lambda_3)\in P^3:\textstyle\sum_j\lambda_j\in Q\}.
\]
The center acts trivially on the tensor product exactly when
$x\in\Lambda$. Thus $\N(x)>0$ requires $x\in\Lambda$, a condition that
can disappear under dilation.

\begin{thm}\label{main}
Suppose that $G$ has type $E_6$ or $E_7$ and $x\in P_+^3\cap\Lambda$.
If $\N(Nx)>0$ for some positive integer $N$, then $\N(x)>0$.
\end{thm}

Neither the lattice condition nor the restriction on the root system can be dropped. In type $E_7$ the center acts
by the nontrivial character on the minuscule representation
$V_{\omega_7}$. Its tensor cube has no invariant. Yet the triple
$(2\omega_7,2\omega_7,2\omega_7)$ admits one. The representation $V_{\omega_7}$
is self-dual, and the three invariant pairings, one on each pair
of factors, can be multiplied as sections on the product of the
three flag varieties.

Even the lattice condition does not suffice for all root systems.
For $\mathrm{Sp}_4(\C)$ the weight $\omega_2$ lies in the root lattice.
Under the covering of $\mathrm{SO}_5(\C)$, the representation
$V_{\omega_2}$ is the standard five-dimensional representation.
An invariant trilinear form on it vanishes on every triple of basis
vectors in an orthonormal basis. Change the sign of a vector occurring
an odd number of times and of one unused vector. This preserves the
form and negates its value. But $V_{2\omega_2}$ consists of traceless
symmetric matrices, on which $(A,B,C)\mapsto\operatorname{tr}(ABC)$
is an invariant. It is nonzero even on three copies of
$\operatorname{diag}(1,1,-2,0,0)$.

Kapovich and Millson conjectured that in every simply laced type
the root-lattice condition suffices to remove the multiplier
\cite[Conjecture~1.4(1)]{km}, \cite[Conjecture~1.5]{kkm}.
After the type $A$ theorem, Kapovich, Kumar and Millson established
the conjecture for $D_4$ \cite{kkm}. Kiers proved it for $D_5$ and
$D_6$ \cite{kiers}. The latter result will enter the proof for $E_7$
through a maximal Levi subgroup of type $D_6$.

To see why a description by inequalities is useful even when
a combinatorial model for the multiplicity is lacking, put
\[
 \T=\{x\in P_+^3:\N(x)>0\},\qquad
 \Ca=\cone(\T)\ \subset (P\otimes_{\Z}\R)^3.
\]
Here $\cone$ denotes the set of finite nonnegative real combinations.
The eigencone theorem gives a rational polyhedral description of
$\Ca$ \cite{bk,ressayre}. Every integral point of $\Ca$ has a positive
multiple in $\T$. One may take rational coefficients in a
conical expression, clear denominators and use addition in $\T$.
Addition follows by realizing invariants as sections on the product
of three flag varieties by Borel--Weil. The product of nonzero
sections is nonzero since this product of flag varieties is irreducible.

A nonzero point of $\Ca\cap\Lambda$ is \emph{indecomposable} if it is not the sum of two nonzero points in this semigroup. These points form its Hilbert basis. A facet of $\Ca$ is \emph{regular} if it meets the interior of the product of the three dominant chambers.

Consider first $E_6$. There are $9\,223$ extreme rays, but
$\Ca\cap\Lambda$ has $10\,422$ indecomposable elements. We verify
positivity for all of them. For $E_7$ the number of regular facets
alone rises from $26\,661$ to $396\,120$. We avoid computing the
Hilbert basis of the full cone.

In type $E_7$ fix a node $j$ and two of the three positions.
The \emph{fundamental pairing} $r$ is the triple with $\omega_j$
in these positions and zero in the third. Self-duality gives $r\in\T$.
Suppose that an indecomposable point $x$ has a positive label at
both chosen positions at $j$. Move from $x$ in the direction $-r$.
If $x$ lies off the regular facets and $x\ne r$,
the first facet met must be regular, at a time $0<t<1$.
On that facet Belkale--Kiers induction separates certain rays whose
coefficients are individual weight coordinates. At the point $x-tr$
these coefficients are either integers or integers minus $t$.
Indecomposability makes the former zero and the latter $1-t$.
This is the restriction used in Section~\ref{facet}.

\begin{ex}\label{example}
The triple $(q,m,m)$ with $q=3\omega_2+3\omega_7$ and
$m=2\omega_1+\omega_4$ illustrates the issue. It is indecomposable in
$\Ca\cap\Lambda$ and belongs to no regular facet, although each of its
weights is singular. The multiplicity is six. We give a path witnessing
positivity in Section~\ref{end}. In particular the reduction to Levi
subgroups on regular facets must be supplemented even for weights
supported on just two vertices of the Dynkin diagram.
\end{ex}

The following consequence concerns a different use of Levi subgroups.
For a standard Levi subgroup $L\subset G$ and an $L$-dominant integral
weight $\lambda$, write $U_\lambda$ for the irreducible $L$-module of
this highest weight. Thus $\lambda$ specifies the action of the center
of $L$ as well.

\begin{cor}\label{levicor}
Let $G$ be as in Theorem~\ref{main}. Let $\mu\in P_+$ and let
$\lambda,\xi\in P$ be $L$-dominant. Suppose $\lambda+\mu-\xi\in Q$.
If $U_{N\xi}$ occurs in
$U_{N\lambda}\otimes V_{N\mu}|_L$ for some positive integer $N$,
then $U_\xi$ occurs in $U_\lambda\otimes V_\mu|_L$.
In particular restriction of representations from $G$ to $L$ satisfies saturation with
this root-lattice condition.
\end{cor}

Section~\ref{applications} proves the corollary and describes what
the two exceptional types imply for the regular facets in $E_8$.
If the type $D$ result announced in \cite{spin} holds,
Theorem~\ref{main} yields three-weight saturation for all simply
laced semisimple groups with no factor of type $E_8$.

\paragraph{Notation.}
We use $x$ for a triple of weights and $N$ for a positive dilation.
The tensor semigroup $\T$ lies in the central-character lattice
$\Lambda$ and spans the real cone $\Ca$. We write $\HB(K,L)$ for
the Hilbert basis of a pointed rational cone $K$ in a lattice
$L$. The pairing between weights and coroots uses Bourbaki node numbers.

\section{The cone and the lattice}\label{inequalities}

\subsection{Conventions}
Normalize the Weyl-invariant inner product $(\, ,\, )$ so that all
roots have squared length two. We identify roots with coroots.
Write $\alpha_i,\omega_i,s_i$ for the simple roots, fundamental weights
and simple reflections, $W$ for the Weyl group and $w_0$ for its
longest element. For $w\in W$, $\ell(w)$ is its length in the
simple reflections. The reflection in a root $\alpha$ is $s_\alpha$. We use Bourbaki numbering. The edges in $E_6$ are
$13,24,34,45,56$, with $67$ added in $E_7$. The $i$th label of $\lambda$
is $\lambda_i=(\lambda,\alpha_i)$ when $\lambda$ denotes a single
weight. For a triple we use $(\lambda_s)_i$ for the label in position
$(s,i)$. The support of a weight is the set of nonzero labels. Set
$\rho=\sum_i\omega_i$, the half-sum of the positive roots. The dual
highest weight is $\lambda^*=-w_0\lambda$.

Coordinates in the fundamental basis are rows. If $C$ is the Cartan
matrix, a root-lattice element has coordinates $bC$ with
$b\in\Z^{\mathrm{rank}\,G}$. Thus the change
\begin{equation}\label{lattice}
 (u,v,b)\longmapsto(u,v,bC-u-v)
\end{equation}
identifies the standard integer lattice with $\Lambda$. In $E_7$ an
equivalent description is
\begin{equation}\label{parity}
 \Lambda=\{x\in\Z^{21}:x c^{\mathsf t}\equiv0\pmod2\},\qquad
 c=(c_0,c_0,c_0),\quad c_0=(0,1,0,0,1,0,1).
\end{equation}
Indeed $\det C=2$ and $C c_0^{\mathsf t}$ is even. Replacing the
second coordinate of $x$ by $xc^{\mathsf t}/2$ identifies this
lattice with $\Z^{21}$. Every integral calculation on a subcone uses
the intersection of its real span with the specified ambient lattice.

\subsection{Regular facets}
For a node $i$, let $P_i$ be the standard maximal parabolic obtained
by deleting $i$. Let $W_J$ be the Weyl group of its Levi, with simple
indices $J=\{j:j\ne i\}$. Identify $W/W_J$ with $W\omega_i$.
For $a=u\omega_i$, where $u$ is the minimal length representative,
let $X_a$ be the closure of the opposite Borel orbit of $uP_i$.
Write
\[
 d=\dim G/P_i,\quad \ell(a)=\operatorname{codim}X_a=\ell(u),\qquad
 h(a)=(\rho,\omega_i-a).
\]
Let $a_{\max}=w_0\omega_i$. For a triple $\mathbf a=(a_1,a_2,a_3)$
of orbit points put
\[
 b_{\mathbf a}(x)=\sum_{s=1}^3(a_s,\lambda_s),\qquad
 I(\mathbf a)=\int_{G/P_i}[X_{a_1}][X_{a_2}][X_{a_3}].
\]
We evaluate $I$ when the codimensions sum to $d$.

The eigencone criterion of Belkale and Kumar, with Ressayre's
irredundancy theorem \cite{bk,ressayre,kiers}, gives the dominance
inequalities and the regular facets
\begin{equation}\label{facets}
 b_{\mathbf a}(x)\ge0,\qquad
 \sum_s\ell(a_s)=d,\quad
 \sum_s h(a_s)=h(a_{\max}),\quad I(\mathbf a)=1.
\end{equation}
In the
ordinary Schubert convention the element indexing the class of $X_a$
is $w=w_0u w_{0,J}$, where $w_{0,J}$ is the longest element of $W_J$.
If $\rho_J$ denotes the half-sum of positive Levi roots, then
\[
 (\rho-2\rho_J+w^{-1}\rho,\omega_i)
       =(\rho,\omega_i-u\omega_i).
\]
This identifies the displayed height test with the condition on the
deformed product. Applying the ordinary inequalities to the three
dual weights gives exactly the sign in \eqref{facets}.

\begin{lem}[Sign of the regular inequalities]\label{sign}
If $I(\mathbf a)\ne0$, then $b_{\mathbf a}$ is nonnegative on
$\Ca$ and integral on $\Lambda$.
\end{lem}
\begin{proof}
By linearity it suffices to take $x\in\T$. View a nonzero invariant as a trilinear form on the three dual
modules. Choose a lowest weight vector $v_s$ of weight $-\lambda_s$
in each dual. Each orbit spans its module. Thus for general $g_s\in G$
the form is nonzero on the triple $(g_sv_s)_s$. By transversality,
the corresponding general translates of the three opposite Schubert
cells meet at a point $gP_i$. Writing $B^-$ for the opposite Borel,
we have $g^{-1}g_s\in P_i u_s^{-1}B^-$. Grade by a common integral
multiple of the fundamental coweight corresponding to $\omega_i$.
The group $P_i$ preserves the decreasing filtration by this degree,
so every component of $g^{-1}g_sv_s$ has degree at least the same
multiple of $-(a_s,\lambda_s)$. Invariance allows a nonzero value
only in total degree zero. Hence $b_{\mathbf a}(x)\ge0$.
Moreover $b_{\mathbf a}$ is integer-valued on $\Lambda$ since
$a_s-\omega_i\in Q$ and $\sum_s\lambda_s\in Q$.
\end{proof}

For later use, when $x$ is on such a facet in $E_7$, Roth's
reduction rule \cite{roth,kiers} identifies $\N(Nx)$ at every
positive integer $N$ with the multiplicity for the semisimple Levi
on the restrictions of $N u_s^{-1}\lambda_s$, where
$a_s=u_s\omega_i$. In the ordinary convention one obtains the
three simultaneous Levi duals, which have the same invariant dimension.
The restricted weights are dominant by minimality of $u_s$. Their
sum before restriction lies in $Q$ and has coefficient zero on
$\alpha_i$ by the facet equality. It therefore belongs to the root
lattice of the Levi. This last observation is essential when applying
saturation separately on the simple factors.

\subsection{Computing the intersections}\label{intersection}
We give the intersection algorithm, including the test that the
ordinary intersection number is exactly one. At a fixed point $v$ of
$G/P_i$, identified with its orbit weight, the tangent weights are
\[
 -\operatorname{sgn}((v,\alpha))\,\alpha,\qquad
 \alpha>0,\quad(v,\alpha)\ne0 .
\]
The positive ones are the normal weights to $X_v$ there. Let $e(v)$
be the product of all tangent weights evaluated at $\rho$, and $n(v)$
the corresponding product of the positive ones. Their number in the
second product is $\ell(v)$. Enumerate the orbit by simple reflections.

Let $f_a(v)$ denote the restriction of the equivariant class of $X_a$
to $v$, evaluated at $\rho$. It vanishes unless $a\le v$ in Bruhat
order, and $f_v(v)=n(v)$. For $a<v$ compute in order of decreasing
$\ell(a)$ by the equivariant Chevalley formula
\begin{equation}\label{chev}
 (h(v)-h(a))f_a(v)
       =\sum_{a\lessdot u=s_\alpha a}|(a,\alpha)| f_u(v).
\end{equation}
The sum is over covers by positive-root reflections. To obtain
\eqref{chev}, multiply by the divisor for $\omega_i$ with equivariant
lift of value $h(v)$ at $v$. Its degree on the invariant curve of
the cover is $|(a,\alpha)|$. The height increases strictly on each
cover. Equivariant localization now gives
\begin{equation}\label{lok}
 I(\mathbf a)=\sum_v\frac{\prod_{s=1}^3 f_{a_s}(v)}{e(v)}.
\end{equation}

For $E_6$ we evaluated \eqref{lok} modulo $1\,000\,003$ and checked
each retained product by exact rational localization. For $E_7$ we
used both $1\,000\,003$ and $1\,000\,033$. These primes exceed the
root heights and positive height differences in \eqref{chev}.
Every product equal to one is retained by the modular tests.
To distinguish residues from actual coefficients, write $d_a$ for
the coefficient of $[X_a]$ in the $\ell(a)$th power of the divisor.
These positive integers are obtained by summing products of cover
degrees from $\omega_i$ to $a$. Expansion of the three powers and
nonnegativity of Schubert products give
\[
 d_{a_1}d_{a_2}d_{a_3}\, I(\mathbf a)\le d_{a_{\max}}.
\]
In type $E_7$ the bound
$d_{a_{\max}}<10^{12}d_{a_1}d_{a_2}d_{a_3}$ held for every retained
triple, and for the additional intersections used to compute rays
in Section~\ref{facet}. The product of the primes exceeds $10^{12}$,
so the residues determine each coefficient.

\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Deleted node &1&2&3&4&5&6&7\\
\midrule
$E_6$ up to permutation &65&284&825&2\,460&825&65&--\\
$E_6$ ordered &348&1\,662&4\,857&14\,589&4\,857&348&--\\
$E_7$ up to permutation &642&3\,446&8\,553&31\,852&17\,764&3\,742&183\\
\bottomrule
\end{tabular}
\end{center}
The ordered totals are $26\,661$ and $396\,120$. To check the
restrictions independently, we also used Billey's formula \cite{billey}
at a point $H$ with $\alpha_i(H)=i$. For a reduced expression
$s_{i_1}\cdots s_{i_l}$ of the minimal representative of $v$, the
factor for position $j$ is
$(s_{i_1}\cdots s_{i_{j-1}}\alpha_{i_j})(H)$. Sum the products
over reduced subwords for the representative of $a$. This is the
complete-flag formula pulled back along $G/B\to G/P_i$, with $B$
the chosen Borel. One can sum the subwords from the right, keeping at
each stage the accumulated coefficient for each minimal representative.
To include the next letter, left multiply by it and keep the term
only if the length increases by one and the new representative is
minimal. Every suffix of a reduced word for a minimal representative
is minimal, so this procedure misses no terms. We used rational
localization in $E_6$ and both primes in $E_7$, recovering the same
rows in both cases.

\section{Multiplicities and type \texorpdfstring{$E_6$}{E6}}\label{six}

\subsection{Two character calculations}
Let $m_\mu(\gamma)$ be the multiplicity of $\gamma$ as a weight of
$V_\mu$, with value zero off its weight set $\wt(V_\mu)$.
For $\eta\in P$ write $A_\eta=\sum_{w\in W}(-1)^{\ell(w)}e^{w\eta}$
in the group ring of $P$. The character formula gives
\[
 A_{\lambda+\rho}\operatorname{ch} V_\mu
   =\sum_{\xi\in P_+}\N(\lambda,\mu,\xi^*) A_{\xi+\rho}.
\]
Every $\xi+\rho$ on the right is the unique strictly dominant
member of its orbit. Comparing its coefficient on both sides gives
\begin{equation}\label{racah}
 \N(\lambda,\mu,\xi^*)=
 \sum_{w\in W}(-1)^{\ell(w)}
 m_\mu\bigl(\xi+\rho-w(\lambda+\rho)\bigr).
\end{equation}
We may stop a branch of the left weak order as soon as its weight
multiplicity vanishes. If $s_iw$ has length $\ell(w)+1$,
the argument $\gamma$ increases to $\gamma+c\alpha_i$ with
$c=(w(\lambda+\rho),\alpha_i)>0$. The new argument has $i$th
label $(\xi,\alpha_i)+1+c$. Its root string, if present, contains
$\gamma$. This proves the assertion. We visit each Weyl element once,
using regularity of $\lambda+\rho$.

Move the argument to its dominant representative. Write
$Q_+=\sum_i\nn\alpha_i$. The multiplicity is zero outside
$\mu-Q_+$, and is one at $\mu$. For the remaining dominant arguments
we use Freudenthal's formula
\begin{align}\label{freud}
 (\|\mu+\rho\|^2-\|\gamma+\rho\|^2)m_\mu(\gamma)
   &=2\sum_{\alpha>0}\ \sum_{\substack{j>0\\
            \mu-\gamma-j\alpha\in Q_+}}
           ((\gamma,\alpha)+2j)m_\mu(\gamma+j\alpha).
\end{align}
The norms strictly increase on the right. All quantities can be
computed over the integers by multiplying the inner product by
$\det C$. A second recursion for dominant $\gamma$ is
\[
 m_\mu(\gamma)=\mathbf 1_{\gamma=\mu}-
   \sum_{1\ne w\in W}(-1)^{\ell(w)}m_\mu(\gamma+\rho-w\rho).
\]
This follows by multiplying the character by the Weyl denominator.
The squared norm increases by $2(\gamma+\rho,\rho-w\rho)>0$.
Both recursions terminate.

\subsection{The Hilbert basis}
For a pointed rational cone $K$ and lattice $L$ in its ambient space,
write $\HB(K,L)$ for the minimal additive generating set of $K\cap L$.
It consists of the nonzero elements that are not a sum of two
nonzero elements of $K\cap L$. Our computations of Hilbert bases
use the integer cone algorithms of Normaliz \cite{normaliz}.
We describe the lattice operations explicitly since the lattice
spanned by the rays can have finite index in the lattice required
by the conjecture.

One way to perform the calculation is to obtain the extreme rays by
dualizing the inequalities, take the primitive generators in $L$,
and subdivide their cone into simplicial cones. In each such cone
include the generators and the nonzero lattice points in their
half-open fundamental parallelepiped. Subtracting integer parts of
coefficients proves generation. Test the union for decomposability,
in order of increasing value of a strictly positive integral linear
form. Equivalently discard $x$ if it dominates a different nonzero
generator $y$ in the order $x-y\in K$. This works because both
points are in the ambient lattice. Section~\ref{simplicial} gives
the integer enumeration for cones of any dimension in their span.

\begin{calc}\label{e6count}
In type $E_6$ the Hilbert basis of $\Ca\cap\Lambda$ has $10\,422$
elements. Their tensor multiplicities are all positive.
\end{calc}
\begin{proof}
Use the $26\,661$ rows of \eqref{facets} and the $18$ dominance
rows. For each row substitute \eqref{lattice}, clear denominators
and divide out the common divisor. In the resulting standard lattice
the cone has dimension $18$ and $9\,223$ primitive extreme ray
generators. Taking the cone of just these generators recovers exactly
the $26\,679$ primitive support rows. The Hilbert basis computation
gives the following counts after transforming back by \eqref{lattice}.
Here the minimum is over the regular rows only.
\[
\begin{array}{c|rrr}
 \min_{\mathbf a}\,3 b_{\mathbf a}(x)&0&3&6\\ \hline
 \text{elements}&10\,097&318&7
\end{array}
\]
All the primitive ray generators occur. Group the basis under
permutation of the three factors and simultaneous duality. Apply
\eqref{racah} and \eqref{freud} to one triple in each orbit. For the
second recursion we enumerated the $51\,840$ Weyl elements, discarding
arguments of norm greater than $\|\mu\|$. Both calculations give
\[
\begin{array}{c|rrrrrrrr}
 \N(x)&1&2&3&4&5&6&7&9\\ \hline
 \text{orbits}&830&72&41&11&5&8&1&1 .
\end{array}
\]
The second computation checks multiplicities. Completeness of the
list uses the Hilbert basis calculation above.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} in type $E_6$]
If $\N(Nx)>0$ and $x\in\Lambda$, then $x$ lies in $\Ca\cap\Lambda$.
Calculation~\ref{e6count} expresses it as a sum of elements of $\T$.
The assertion follows by addition.
\end{proof}

For the rest of the proof of Theorem~\ref{main}, the group has type
$E_7$. The possible simple factors of a proper Levi subgroup have
types $A$, $D_4,D_5,D_6$ or $E_6$. Consequently Roth's rule in
Section~\ref{inequalities}, the results of \cite{kt,kkm,kiers} and the
case just proved give the following fact.
\begin{equation}\label{facetsat}
 x\in\Ca\cap\Lambda,\quad b_{\mathbf a}(x)=0
 \text{ for a regular facet}\quad\Longrightarrow\quad \N(x)>0 .
\end{equation}

\section{Weights with small support in type \texorpdfstring{$E_7$}{E7}}
\label{small}

We first establish three special cases used in the general argument.
The other weights will be unrestricted in size. For a dominant weight
$\lambda$ put $|\lambda|=\sum_i(\lambda,\alpha_i)$.

\subsection{A finite calculation with two variable weights}

\begin{lem}\label{box}
If $x=(\lambda,\mu,\xi^*)\in\Ca\cap\Lambda$ and $|\mu|\le2$, then
$\N(x)>0$.
\end{lem}
\begin{proof}
For $\mu=0$ the claim follows from Schur's lemma. Set $\beta=\xi-\lambda$.
By the root-string argument for \eqref{racah}, occurrence at scale $N$
implies that $N\beta$ is a weight of $V_{N\mu}$. Hence $\beta$ lies in
the convex hull of $W\mu$. Its dominant representative $\beta^+$
satisfies $\mu-\beta^+\in Q_+$, since $\mu-w\mu\in Q_+$ for every $w$
and $\beta\in\mu+Q$. To see directly that $\beta^+$ is a weight,
start at $\gamma=\mu$. If $\gamma-\beta^+=\sum_i c_i\alpha_i\in Q_+$
is nonzero, then
\[
 (\gamma,\gamma-\beta^+)=\|\gamma-\beta^+\|^2+
                         (\beta^+,\gamma-\beta^+)>0.
\]
Some $i$ with $c_i>0$ satisfies $(\gamma,\alpha_i)>0$.
The root string allows us to replace $\gamma$ by $\gamma-\alpha_i$.
Repeating gives $\beta^+$ and hence $\beta\in\wt(V_\mu)$.

Put $D=(\|\mu\|^2-\|\beta\|^2)/2$. This is a nonnegative integer, since $(\beta,\mu-\beta)$ is integral and $Q$ is even. With $u=\lambda+\rho$ and $v=\xi+\rho$,
\[
 \|v-wu\|^2=\|\beta\|^2+2(v,u-wu).
\]
If a reduced word for $w$ contains $s_i$, expand $u-wu$ by telescoping
along the word from left to right. At the first occurrence of $s_i$
the summand is $(u,\alpha_i)$ times a positive root whose coefficient
of $\alpha_i$ is one, since the preceding reflections have indices
different from $i$. Every other summand is a positive multiple of a
positive root. Thus a term containing $s_i$ vanishes if
\begin{equation}\label{truncate}
 ((\lambda,\alpha_i)+1)((\xi,\alpha_i)+1)>D.
\end{equation}
All terms omitting $s_i$ are unchanged by adding the same multiple of
$\omega_i$ to the two end weights.

For each $\beta$ write
\[
 (\lambda,\alpha_i)=\max(0,-(\beta,\alpha_i))+t_i,\qquad
 (\xi,\alpha_i)=\max(0,(\beta,\alpha_i))+t_i .
\]
Let $k_i$ be the smallest positive integer $k$ with
$k(k+|(\beta,\alpha_i)|)>D$. It suffices to test
$0\le t_i\le k_i-1$. The last value represents that entire ray by
\eqref{truncate}. When $D=0$ only the identity contributes and the
extremal weight has multiplicity one.

The finite calculation has the following steps.
\begin{enumerate}
\item Take the seven fundamental weights and the $28$ unordered sums
of two, with repetitions. For each $\mu$ enumerate the dominant
weights starting at $\mu$, subtracting positive roots $\alpha$ with
$(\gamma,\alpha)\ge2$ from a current dominant weight $\gamma$ and
moving the result to the dominant chamber. Include all Weyl translates.
For every dominant nonhighest weight $\gamma'$ some simple
raising operator acts nontrivially. Move $\gamma'+\alpha_i$ to a
dominant weight $\gamma$ by $w$. Then
$(\gamma,w\alpha_i)=(\gamma',\alpha_i)+2\ge2$,
so $w\alpha_i$ is positive and the required subtraction occurs.
The root-string property gives the converse.
\item For each weight $\beta$ test \eqref{racah} in the indicated
box and retain the maximal elements of its zero set under
coordinatewise comparison. Positivity is upward closed by multiplying
by the invariant in $(\omega_i,0,\omega_i)$.
\item For every retained point find a regular inequality
$b_{\mathbf a}(x)<0$ whose coefficient of $t_i$ is zero for every
coordinate at its last value. These coefficients are always
nonnegative, by evaluation on the same fundamental pairings.
The inequality therefore excludes all points truncating to a point
below the retained one, including every unbounded direction.
\end{enumerate}
There are $64\,167$ maximal zero points in all. Every one admits the
indicated violated inequality. In one ordering $36\,318$ different
rows suffice. As a check on the weight enumeration, summing the
multiplicities with their orbit sizes agrees with the Weyl dimension
formula for each of the $35$ representations. The dimensions sum
to $12\,376\,953\,665$. This proves the lemma.
\end{proof}

\subsection{A weight on a fundamental ray}
\begin{prop}\label{ray}
For $x\in\Ca\cap\Lambda$, if one weight is $m\omega_i$, $m\in\nn$,
then $\N(x)>0$.
\end{prop}
\begin{proof}
Put the weight in the first position. In \eqref{lattice} set
$u=m e_i$, with $e_i$ the $i$th unit row. Thus the free coordinates
$(m,v,b)$ form a standard lattice of dimension $15$. Write $K_i$
for the cone obtained by this substitution. Take the primitive support
rows and extreme rays of $K_i$ by duality, discarding zero restrictions.
For $i\ne4$ compute the Hilbert basis directly in this lattice.
The last two columns refer to \eqref{racah} after returning to
weight coordinates and identifying all permutations.
\begin{center}
\begin{tabular}{@{}crrrrr@{}}
\toprule
$i$& Rays& Facets& Hilbert basis& Orbits tested& Largest $\N$\\
\midrule
1&1\,101&4\,504&1\,325&672&6\\
2&4\,134&10\,333&4\,675&2\,334&11\\
3&7\,065&19\,309&9\,147&4\,491&64\\
5&11\,445&26\,116&15\,976&7\,785&154\\
6&2\,901&12\,398&3\,426&1\,708&27\\
7&309&2\,153&312&162&3\\
\bottomrule
\end{tabular}
\end{center}
Every multiplicity is positive. This proves the six cases by addition.

For $i=4$ there are $311\,456$ distinct nonzero primitive restrictions
of the inequalities. The cone has a generating list of $21\,169$ primitive rays
and $36\,150$ facets. To obtain generators one can dualize the
restricted inequalities. We used the following two checks on the
generating list, which suffice independently of extremality. The cone of the $21\,169$ vectors has dimension
$15$. Each of its primitive facet normals belongs to the restricted
list, and every vector satisfies all the restrictions. These
inclusions show that its cone equals $K_4$. For each of the
$36\,150$ proposed primitive normals the vectors on which it vanishes
have rank at least $14$ modulo $1\,000\,003$, hence also over $\mathbb Q$.
Thus each really does support a facet. Returning to the original triples and applying \eqref{racah} gives $10\,255$
permutation classes, with multiplicities between one and four.

Assume that the assertion fails for $K_4$ and minimize
$\sum_s|\lambda_s|$. By additivity the resulting point $x$ is
indecomposable in the lattice points of $K_4$. By Lemma~\ref{box}
and \eqref{facetsat} every weight has label sum at least three and
every regular inequality is strict.

If the second and third weights have disjoint supports, require at
each node one of those two labels to vanish. Interchanging the two
weights leaves $64$ choices. For each choice the remaining generators
span the corresponding face. Take its Hilbert basis.

Otherwise choose the first common node $j$ of these two weights in
the order
\begin{equation}\label{order}
                       7,\ 1,\ 2,\ 6,\ 3,\ 5,\ 4 .
\end{equation}
Let $r$ be the point corresponding to $(0,\omega_j,\omega_j)$.
Move from $x$ along $-r$ to the boundary, writing $t$ for the largest
real $s\ge0$ with $x-sr\in K_4$. The regular inequalities are strict
and both coordinates to be decreased are positive. Hence $t>0$.
If $t\ge1$, $x=r+(x-r)$ is a nontrivial decomposition. Thus a
primitive facet normal $\varphi$ of $K_4$ satisfies
\[
        0<\varphi(x)<\varphi(r),\qquad \varphi(r)\ge2,\qquad \varphi(x-tr)=0 .
\]
In particular $x$ belongs to the cone spanned by $r$ and those
generators annihilated by $\varphi$.

There is a useful deletion in this last list. If a weight coordinate
outside the support of $r$ is nonzero in just one of the remaining
generators and its value is one, that generator has integral coefficient
in every expansion of $x$. A positive coefficient would allow its
subtraction, with positive $\varphi$-value left over. Delete the generator
and repeat. If this would force the first label $m$ to vanish,
discard the case. Also discard an empty list, since $tr$ is not
integral.

For each $j$ and each normal with $\varphi(r)\ge2$, take the Hilbert basis
of the remaining cone with $r$ adjoined. Retain $0<\varphi(x)<\varphi(r)$
when a normal is used, label sums at least three, and no earlier
common node. The last column identifies the two orders of the last
two weights and removes repetitions within the row.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Case&Cones&Basis elements&Retained&Distinct\\
\midrule
Disjoint&64&76\,158&9\,514&946\\
$7$&4\,929&110\,744&34\,420&10\,258\\
$1$&6\,782&184\,653&53\,916&17\,758\\
$2$&8\,544&324\,093&94\,392&32\,338\\
$6$&8\,068&294\,144&67\,930&23\,274\\
$3$&9\,708&433\,486&85\,178&31\,244\\
$5$&9\,908&472\,693&72\,248&25\,786\\
$4$&11\,356&718\,784&74\,094&28\,495\\
\bottomrule
\end{tabular}
\end{center}
For each of the $170\,099$ entries $x$ test whether some primitive
generator $y\ne x$ of $K_4$ leaves $x-y$ satisfying all $36\,150$
facet inequalities. If so $x$ is decomposable. The $960$ entries
left represent $928$ triples up to all permutations. Their
multiplicities by \eqref{racah} are positive, with maximum $434$.
This proves the proposition.
\end{proof}

\subsection{Disjoint supports}
\begin{lem}\label{disjoint}
If $x\in\Ca\cap\Lambda$ has three pairwise disjoint supports,
then $\N(x)>0$.
\end{lem}
\begin{proof}
Proposition~\ref{ray} permits us to assume that every support contains
at least two nodes. Enlarge the three sets if necessary to a partition
of the seven nodes into sets of sizes $3,2,2$. Six nodes are already needed to
supply two per weight, and the seventh node can be assigned to one
of the three sets. Up to permutation of
the weights there are $\binom73\binom42/2=105$ choices.
Restrict \eqref{facets} and dominance to each of these subspaces.
The resulting cone has dimension seven in each case. Compute the
Hilbert basis with the restriction of \eqref{parity}, replacing any
coordinate of odd coefficient in that congruence by half the parity
sum. Over all choices this gives $36\,140$ elements, or $7\,709$
up to permutation. The smallest multiplicity is positive and the
largest is $154$, by \eqref{racah}. The claim follows by addition.
\end{proof}

\section{Subtracting a fundamental pairing}\label{facet}

Suppose that Theorem~\ref{main} fails in type $E_7$, and choose a
counterexample $x$ with minimal $\sum_s|\lambda_s|$. Every nonzero
summand of a nontrivial decomposition of $x$ in $\Ca\cap\Lambda$
would be in $\T$ by minimality. Thus $x$ is indecomposable. By
\eqref{facetsat} all the regular inequalities are strict.
Section~\ref{small} shows that
\begin{equation}\label{supports}
 |\lambda_s|\ge3,\qquad |\supp\lambda_s|\ge2\quad(1\le s\le3),
 \qquad\text{some node occurs in at least two supports}.
\end{equation}

Take the first such node $j$ in the order \eqref{order}. For a choice
of two weights with positive $j$th label let $r$ be the triple
having $\omega_j$ in those positions and zero in the remaining one.
If all three labels are positive, choose the pair to include one
weight maximizing $(\lambda_s,\omega_j)$ among the three.
As in Proposition~\ref{ray}, at
$t=\max\{u\ge0:x-ur\in\Ca\}$ we find a regular facet with linear
functional $\varphi=b_{\mathbf a}$ such that
\begin{equation}\label{slack}
       0<t=\frac{\varphi(x)}{\varphi(r)}<1,\qquad
       0<\varphi(x)<\varphi(r),\qquad z=x-tr\in F=\Ca\cap\ker\varphi .
\end{equation}
By Lemma~\ref{sign}, $\varphi$ is integral on $\Lambda$, so $\varphi(r)\ge2$. This holds for
any available pair, without the convention on the first node or the
maximizing weight. We use the convention only to shorten the enumeration.

\subsection{The coordinates of a regular facet}
For $\mathbf a=(u_1\omega_i,u_2\omega_i,u_3\omega_i)$ set
\[
  P_F=\{(s,k):(u_s\omega_i,\alpha_k)>0\},\qquad
  F_0=\{y\in F:y_p=0\ \text{for every }p\in P_F\}.
\]
Write $y_p$ for the indicated fundamental weight coordinate.
We recall explicitly the description of $F$ by Belkale and Kiers
\cite[Theorems~1.6, 1.7, 1.11 and 1.13]{bki}, in the opposite
Schubert convention of Section~\ref{inequalities}.
There are vectors $R_p\in F$, one for each $p\in P_F$, with
\begin{equation}\label{facedecomp}
 (R_p)_{p'}=\delta_{pp'}\quad(p'\in P_F),\qquad
 y=\sum_{p\in P_F}y_pR_p+y_0,\quad y_0\in F_0\quad(y\in F).
\end{equation}
The symbol $\delta_{pp'}$ is the Kronecker delta. The following
instructions compute the vectors and a generating set of $F_0$.

\begin{enumerate}
\item For $p=(s,k)$ replace $a_s$ by $s_k a_s$ in $\mathbf a$ to
obtain $\mathbf a'$. The codimension increases by one. For each
position $(t,l)$ with $(a'_t,\alpha_l)<0$, replace $a'_t$ by
$s_l a'_t$. The ordinary intersection number of the resulting triple
is $(R_p)_{t,l}$. Set the other entries to zero. No height constraint
is imposed on this second product. The rule follows from the change
of Schubert convention $w=w_0u w_{0,J}$ and $w_0=-1$.
We checked \eqref{parity} and the first identity in \eqref{facedecomp}
for each $R_p$.
\item Put $B=2C^{-1}$ and $\beta_i=B_{ii}$. Embed a Levi weight in the
span of the other fundamental weights and extend linearly by the rule
\[
     \omega_k\longmapsto \beta_i\omega_k-B_{ki}\omega_i,\qquad k\in J.
\]
This is $\beta_i$ times the extension perpendicular to $\omega_i$.
In position $s$ apply $u_s$ to the extended weight. Finally apply
\[
                     \pi_F(y)=y-\sum_{p\in P_F}y_pR_p
\]
to the resulting triple. Denote the composite by $M_F$. Under the
ordinary convention one first takes all three Levi duals, which
preserves the Levi cone. The image of the semisimple Levi tensor cone
under $M_F$ is therefore $F_0$ by the induction theorem.
\item For each factor of that Levi take the extreme rays of its
tensor cone, extending by zero on the other factors. They are obtained
by \eqref{facets} in the lower rank, or directly by the three
pairings in type $A_1$. The input sizes are
\[
\begin{array}{c|rrrrrrr}
 i&1&2&3&4&5&6&7\\ \hline
 \text{Levi type}&D_6&A_6&A_1 A_5&A_2 A_1 A_3&A_4 A_2&D_5 A_1&E_6\\
 \text{rays}&3\,258&360&115&29&50&495&9\,223 .
\end{array}
\]
Apply $M_F$, delete zero images and identify proportional vectors.
For each ray take the primitive vector in $\Lambda$ by first taking
the primitive integer vector and doubling it if \eqref{parity} fails.
Call the resulting list $X_F$. Redundant vectors can be removed by
taking extreme rays once more.
\end{enumerate}

The following identity fixes the direction of induction.
Let $\mathsf U$ be the block matrix acting on rows by
the $u_s$, let $\Pi$ represent $\pi_F$, and let $e_{s,k}$ denote
the coordinate row in position $(s,k)$. Complete the matrix of $M_F$
to a square matrix by putting zero rows at the three deleted positions.
Let $\mathbf b$ be the column for twice the facet functional, so that
$y\mathbf b=2\varphi(y)$. The three rows $e_{s,i}\mathsf U\Pi$ coincide in each
of the $66\,182$ cases. Write $\tau$ for their common value. Then
\begin{equation}\label{inductionmatrix}
           \mathsf U^{-1}M_F=\beta_i\Pi-\mathbf b\tau .
\end{equation}
The extension on each block subtracts $B_{ki}e_{s,i}$ from
$\beta_i e_{s,k}$, also giving zero if $k=i$. After multiplication by
$\mathsf U\Pi$ the subtracted row becomes $B_{ki}\tau$.
The column made of three copies of $B_{:,i}$ becomes $\mathbf b$ under
$\mathsf U^{-1}$ because the Weyl action preserves the inner product.

For $y\in F$, write $v_s=u_s^{-1}y_s$ and let $\bar v_s$ be its
restriction to the Levi. Multiplying \eqref{inductionmatrix} by $y$
and using $y\mathbf b=0$ gives
\[
                y=\sum_{p\in P_F}y_p R_p+
                       \beta_i^{-1}M_F(\bar v_1,\bar v_2,\bar v_3).
\]
The restricted triple is in the Levi cone by Roth's rule on rational
points and continuity. We checked \eqref{inductionmatrix} on each
facet orbit. For an integral check, the Levi root-sum lattice has basis
\[
   e_{1,k}-e_{3,k},\quad e_{2,k}-e_{3,k},\quad
   \sum_{\ell\in J} C_{k\ell}e_{3,\ell}\qquad (k\in J).
\]
The first two sets transfer both weights to the third
position, where their sum with the third weight belongs to the Levi
root lattice. Applying $M_F/\beta_i$ to these $18$ rows on each orbit
gave $1\,191\,276$ integral images satisfying \eqref{parity}.

\subsection{A restriction on indecomposable points}
\begin{lem}\label{remove}
Let $x$ be an indecomposable element of $\Ca\cap\Lambda$ satisfying
\eqref{slack}. For $p\in P_F$ we have $x_p=r_p$. In particular
\[
 x\in\cone\bigl(X_F,\ \{R_p:p\in P_F,\ r_p=1\},\ r\bigr).
\]
\end{lem}
\begin{proof}
By \eqref{facedecomp}, the coefficient of $R_p$ in $z$ is
$x_p-tr_p$. If it is at least one, then $x-R_p$ belongs to
$\Ca\cap\Lambda$ and still has strictly positive $\varphi$-value.
Thus $0\le x_p-tr_p<1$. Since $x_p$ is integral, $r_p$ equals
zero or one, and $0<t<1$, the conclusion follows.
\end{proof}

By Lemma~\ref{remove} at most two of the vectors $R_p$ are retained,
each with coefficient $1-t>0$. Every coordinate in the support of
a retained vector is therefore positive in $x$.

For example, let $i=1$ or $7$ and consider the facet with normal
$(\omega_i,\omega_i,-\omega_i)$. If $j=i$, the only possible
pair in \eqref{slack} consists of positions one and two.
The retained $R_p$ are respectively the pairings of the first
and third and of the second and third positions at $i$.
The third weight therefore contains $\omega_i$ as well.
By our choice of the pair we may suppose that
$(\lambda_1,\omega_i)\ge(\lambda_3,\omega_i)$. Then
$\varphi(x)\ge(\lambda_2,\omega_i)$. By Lemma~\ref{remove} the second weight has label one
at $i$ and at least two more fundamental summands by \eqref{supports}.
Rows one and seven of $B$ are
\[
 (4,4,6,8,6,4,2),\qquad (2,3,4,6,5,4,3).
\]
In either case $2(\lambda_2,\omega_i)\ge2B_{ii}=2\varphi(r)$, contrary
to \eqref{slack}. We may omit just these two choices.
For these two facets and other $j$ one can use the original Levi
ray incidences. The dimension of $F$ is $20$ and $|P_F|=2$,
so the image $F_0$ and the Levi cone both have dimension $18$.
Only in this use of the original incidences is injectivity needed.

\section{The finite calculation in type \texorpdfstring{$E_7$}{E7}}\label{end}

\subsection{Covering the possible points}
We give the enumeration in detail. Its output of interest is the set
of indecomposable points satisfying \eqref{supports} off the regular
facets. Each subcone below need only contain the points still under consideration.

For each orbit of triples in \eqref{facets} under the symmetric group
on three letters, and for each $j$, try all three positions for the
zero weight of $r$. Omit $\varphi(r)<2$ and the two cases just ruled out.
Begin with the cone of Lemma~\ref{remove}. The following operations
replace a cone by smaller cones covering the points being sought.

\begin{enumerate}
\item At a node earlier than $j$ in \eqref{order} at most one weight
can have positive label. One may branch on the permitted weight
and remove all generators with a positive entry in either forbidden
position. A positive entry already forced by some retained $R_p$ fixes
this choice, and two such forced entries in different weights rule out
the branch.
\item In a list of generators, a column having just one nonzero
entry, equal to one, forces an integral coefficient. If the
corresponding row is $r$, the branch is empty. Otherwise the
coefficient is zero by indecomposability and $\varphi(x)>0$. Remove the
row and repeat. One may also discard a list whose combined support
cannot satisfy \eqref{supports}.
\item Let $\mathcal Y$ be the remaining sublist of $X_F$ and $\mathcal Y'$ the other
generators, including $r$. To subdivide $\cone(\mathcal Y,\mathcal Y')$ choose $e\in \mathcal Y$.
For every facet functional $H$ of $\cone(\mathcal Y)$ with $H(e)>0$ put
$\mathcal Y_H=\{u\in \mathcal Y:H(u)=0\}$. Replace the cone by the cones
$\cone(\mathcal Y_H,\mathcal Y',e)$, keeping just the inclusion-maximal lists $\mathcal Y_H$.
For every $v\in\cone(\mathcal Y)$ subtract the largest nonnegative
multiple of $e$ leaving $v$ in the cone. The remainder is on a facet
of this kind. The coefficient subtracted can be zero.
If $\mathcal Y$ spans just one ray the remainder is zero. In the recursion
one may use all supporting rows of the original $\cone(X_F)$,
since deleting by a zero coordinate and taking exposed faces
produce faces of that cone.
\end{enumerate}

Step 3 decreases $|\mathcal Y|$. The subdivision can stop at any stage
and the Hilbert basis of the current cone can then be computed.
A point indecomposable in $\Ca\cap\Lambda$ remains
indecomposable in any such subcone containing it.

\subsection{Integer enumeration in small cones}\label{simplicial}
The following enumeration avoids taking the entire Hilbert basis
in the last step. Use the free coordinates
of \eqref{parity}, and write the generators as rows $Y_1,\dots,Y_m$,
with $Y_m=r$. All the preceding rows are in $\ker\varphi$.
If the rows are dependent, take a nonzero relation. It has both signs,
by pointedness, and has coefficient zero at $r$. Subtracting the
largest possible multiple of this relation from a nonnegative
expression of a point makes at least one of the positive-coefficient
rows disappear. Recurse once for each such deletion. One may reverse
the relation to use the sign occurring fewer times.

For independent rows, unimodular column operations put the matrix in
lower triangular form $(h_{ij})$, with $h_{ii}>0$ and trailing
zero columns. Put $D_0=\prod_i h_{ii}$. An indecomposable point of
interest cannot equal any row and has an expansion
$\sum_i (n_i/D_0)Y_i$ with $0\le n_i<D_0$, by Cramer's rule and
subtraction of any generator with coefficient at least one.
Enumerate backwards using the congruences
\begin{equation}\label{triangular}
       h_{ii} n_i+\sum_{q>i} n_q h_{qi}\equiv0\pmod{D_0}.
\end{equation}
For fixed later entries the solutions are spaced $D_0/h_{ii}$ apart.
More precisely, set $c_i=\sum_{q>i}n_q h_{qi}$. A choice is possible
exactly when $h_{ii}$ divides $c_i$. In that case take the least
nonnegative residue of $-c_i/h_{ii}$ modulo $D_0/h_{ii}$ and add
$jD_0/h_{ii}$ for $j=0,\ldots,h_{ii}-1$. Thus the enumeration uses only
integer division, even in a proper subspace of the ambient space.
Require $n_m>0$ for output. In particular $h_{mm}=1$ rules out the
whole list. A coefficient vector which dominates a different nonzero
solution coordinatewise is decomposable. Solutions with $n_m=0$
can be used for this comparison. Comparing with only some solutions
may increase the number of candidates, but cannot discard an
indecomposable one.

For larger lists the same computation can use a Hilbert basis in the
ambient lattice, as in Section~\ref{six}. If one switches methods during the enumeration, the second method is applied to the entire cone. The
two methods require neither that the rays span the lattice integrally
nor that the cone have full dimension.

\subsection{The test for decomposability}
Retain \eqref{slack}, \eqref{supports} and the prescribed first
common node. Identify permutations. For \emph{each} available
fundamental pairing $r'$ of a candidate $x$, there must be a regular
inequality $\varphi$ with
\begin{equation}\label{allpairs}
          0<\varphi(x)<\varphi(r'),\qquad x_p=r'_p\quad(p\in P_{\ker\varphi\cap\Ca}).
\end{equation}
This is Lemma~\ref{remove} applied anew, with $r'$ in place of $r$.
Discard any point missing such a witness. Also discard any point
with equality on a regular facet, by \eqref{facetsat}.

The last integer test asks whether there is a $y\in\Lambda$ satisfying
\begin{equation}\label{proper}
 y\notin\{0,x\},\qquad 0\le y\le x,\qquad
 0\le \varphi(y)\le \varphi(x)\quad\text{for every regular row }\varphi .
\end{equation}
The vector inequalities are coordinatewise. They give a bounded
integer problem of dimension $|\supp x|$, where $\supp x$ is the
set of nonzero coordinates in the triple. Feasibility is
equivalent to decomposability in $\Ca\cap\Lambda$.

One may restrict the regular rows to
$\supp x$, discard duplicates, and try successive integers from
$0$ to $x_p$ in each coordinate $p$. For a partially assigned $y$,
bound the contribution of each unassigned coordinate to a row by
the interval with endpoints $0$ and $\varphi_p x_p$, where $\varphi_p$ is the
coefficient of that row. Return from this branch if the sum of the
intervals and the assigned value misses $[0,\varphi(x)]$. At a leaf test
\eqref{parity} and the two exclusions in \eqref{proper}.
For efficiency a previously computed list of points of the cone can
be tried first. Every successful subtraction is checked against all
the inequalities. The choice and completeness of this preliminary
list are immaterial because \eqref{proper} is tested exhaustively
on the remaining distinct triples.

\begin{calc}\label{answer}
Up to permutation, the only indecomposable point of $\Ca\cap\Lambda$
satisfying \eqref{supports} and lying off the regular facets is
\[
      (3\omega_2+3\omega_7,\ 2\omega_1+\omega_4,\ 2\omega_1+\omega_4).
\]
\end{calc}
\begin{proof}
The seven standard
maximal parabolics give $66\,182$ permutation orbits of
facets. For each of them we applied the three choices of pair at
each node, with the omissions described above. Thus we have $7\cdot66\,182-2=463\,272$ choices of facet orbit
and common node. Counting the positions of the pair and requiring
$\varphi(r)\ge 2$ gives $875\,218$ cases. One can reproduce the
indecomposable list by taking the Hilbert basis of the cone in
Lemma~\ref{remove} for each case, retaining the points satisfying
\eqref{slack} and \eqref{supports} with strict regular inequalities
and the prescribed first common node, and keeping exactly those for
which \eqref{proper} has no solution. This works in both directions.
The first pairing chosen for an indecomposable point puts it on one
of the lists, and \eqref{proper} removes every decomposable point,
even if both summands lie outside the subcone in question.

The counts below use the subdivisions of Section~\ref{end}.
Section~\ref{computations} describes the preliminary subtractions
and the verification of the resulting list.
The columns give the deleted node, the number of cones after
subdivision, the number of retained candidates after removing
duplicates within each group of cases, the number passing
\eqref{allpairs} with no regular equality, and the number for which
no preliminary subtraction was found. Repetitions between groups
of cases are counted.
\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
 $i$&Cones&Candidates&Strict, all pairs&Left\\
\midrule
1&10\,166\,486&71\,067\,808&13\,147\,110&0\\
2&1\,048\,750&9\,147\,828&1\,066\,543&2\\
3&220\,343&4\,122\,024&692\,317&2\\
4&441\,293&5\,095\,468&843\,788&2\\
5&232\,211&4\,778\,295&772\,656&1\\
6&2\,302\,551&8\,871\,574&1\,161\,917&2\\
7&17\,113\,485&103\,138\,500&17\,607\,080&1\\
\midrule
Total&31\,525\,119&206\,221\,497&35\,291\,411&10\\
\bottomrule
\end{tabular}
\end{center}

Subtraction removed $35\,291\,401$ entries. The remaining ten entries
represented the following four triples $(q,m,m)$, occurring
$2,1,6,1$ times respectively. The fourth column counts all solutions
of \eqref{proper} before identifying $y$ with $x-y$. Only six
coordinates are nonzero in each of the four problems.
\begin{center}
\begin{tabular}{@{}cllrr@{}}
\toprule
 & $q$& $m$& Solutions& $\N(q,m,m)$\\
\midrule
1&$3\omega_5+\omega_7$&$3\omega_1+\omega_5$&4&11\\
2&$15\omega_2+\omega_5$&$5\omega_1+5\omega_5$&28&9\\
3&$3\omega_2+3\omega_7$&$2\omega_1+\omega_4$&0&6\\
4&$3\omega_2+3\omega_5$&$5\omega_1+\omega_4$&4&11\\
\bottomrule
\end{tabular}
\end{center}
For rows one, two and four, respectively, one can take
\[
 \begin{gathered}
 (\omega_5,\omega_5,\omega_1),\qquad
 (3\omega_2+\omega_5,2\omega_1+\omega_5,2\omega_1+\omega_5),\\
 (\omega_2+\omega_5,\omega_4,2\omega_1).
 \end{gathered}
\]
Both summands for each of these decompositions have a regular
equality. The numbers of equalities on $y$ and $x-y$, respectively,
are $(2,41)$, $(3,4)$ and $(1,32)$. For the third triple the only
decompositions use the zero triple. It satisfies every regular
inequality strictly, as one checks by substitution in \eqref{facets}.
The multiplicities in the last column follow from \eqref{racah} and \eqref{freud}.
\end{proof}

\subsection{A path for the indecomposable triple}
There is a short direct check of positivity for the third row.
Set $q=3\omega_2+3\omega_7$, $m=2\omega_1+\omega_4$. Consider the
path starting at zero with successive increments
\[
\begin{array}{llll}
\omega_7,&\omega_5-\omega_4,&\omega_7,&\omega_4-\omega_1-\omega_5,\\
\omega_2-\omega_1,&\omega_1+\omega_5-\omega_4,&
\omega_2-\omega_1,&\omega_2+\omega_7-\omega_5 .
\end{array}
\]
They lie in $W\omega_7$, the orbit of the minuscule weight. Translating
the path by $m$ gives a dominant path ending at $q$. To check the
highest weight of its crystal component before translation, let
$p_0=0,p_1,\ldots,p_8$ be the successive vertices and use the simple
Pitman transforms
\[
       (\mathcal P_i p)_k=p_k-\min_{0\le j\le k}(p_j,\alpha_i)\alpha_i .
\]
The labels of each increment are $0,\pm1$, so the formula on
vertices determines the transformed path. Apply $\mathcal P_1,\dots,\mathcal P_7$ in
that order nine times. The corresponding $63$ reflections have
product $-1=w_0$, and there are $63$ positive roots, so this is a
reduced expression. The resulting vertices after the origin are
\[
\begin{gathered}
  \omega_7,\quad \omega_1,\quad \omega_1+\omega_7,\quad
  2\omega_1,\quad 2\omega_1+\omega_7,\\
  2\omega_1+\omega_6,\quad 2\omega_1+\omega_5,\quad 2\omega_1+\omega_4 .
\end{gathered}
\]
By the path model and the highest-path property
\cite[Corollary~2.10 and \S4.4]{bbo}, this is a highest path of weight
$m$ in the component of the original path. The tensor product rule
now gives $V_q\subset V_m\otimes V_m$.

\begin{proof}[Proof of Theorem~\ref{main} in type $E_7$]
A minimal counterexample must satisfy \eqref{supports} and lie off
all regular facets. It is indecomposable, so Calculation~\ref{answer}
leaves only the preceding triple. Its invariant is nonzero, a
contradiction.
\end{proof}

\section{Restriction and products}\label{applications}

\begin{proof}[Proof of Corollary~\ref{levicor}]
Let $J$ be the simple indices of $L$. For a weight $\eta$ write
$\eta_i=(\eta,\alpha_i)$. The Weyl denominator for $L$ gives
\begin{equation}\label{levisum}
 [U_\lambda\otimes V_\mu|_L:U_\xi]
 =\sum_{w\in W_J}(-1)^{\ell(w)}
 m_\mu(\xi+\rho-w(\lambda+\rho)).
\end{equation}
Here the brackets denote multiplicity. We use the full weight space
of the maximal torus, retaining the central character of $L$.
The difference of $\rho$ and the half-sum of positive Levi roots
is $W_J$-fixed, which justifies the shift in \eqref{levisum}.

Set $\beta=\xi-\lambda$ and $D=(\|\mu\|^2-\|\beta\|^2)/2$.
Choose a weight $\delta$ supported on the complement of $J$ so
that $\lambda'=\lambda+\delta$ and $\xi'=\xi+\delta$ are dominant
for $G$ and $\lambda'_i\xi'_i\ge D$ for every $i\notin J$.
At every positive integral scale $N$ we then have
\[
             (N\lambda'_i+1)(N\xi'_i+1)>N^2D .
\]
By the proof of \eqref{truncate}, all terms whose reduced words use a
simple reflection outside $J$ vanish in the full tensor product formula
at this scale. Those
in $W_J$ are unchanged by adding $N\delta$ to both end weights.
Consequently
\[
  [U_{N\lambda}\otimes V_{N\mu}|_L:U_{N\xi}]
    =\N(N\lambda',N\mu,N(\xi')^*).
\]
The triple on the right before dilation satisfies the root-lattice
condition because $(\xi')^*\equiv-\xi'\pmod Q$.
Theorem~\ref{main} applies. Taking $\lambda=0$ gives the restriction
assertion.
\end{proof}

For the next consequence we state the type $D$ input separately.
The calculations above use type $D$ only up to $D_6$.

\begin{cor}\label{prod}
Assume three-weight saturation in type $D_n$ for every $n\ge4$.
Then Theorem~\ref{main} holds for every connected simply laced
complex semisimple group with no simple factor of type $E_8$.
\end{cor}
\begin{proof}
Pull back the representations to the simply connected cover. The
pullback preserves invariants by surjectivity. Each representation of
the cover is an external tensor product on the simple factors. The
root-lattice condition separates over those factors, and the invariant
space is the tensor product of the corresponding invariant spaces.
Apply \cite{kt} on factors of type $A$, the stated assumption on those
of type $D$, and Theorem~\ref{main} on the remaining factors.
\end{proof}

\begin{cor}
In type $E_8$ three-weight saturation holds on all regular facets
associated with the maximal parabolics obtained by deleting a node
$i\in\{2,\ldots,8\}$. Assuming saturation for $D_7$, it holds on
every regular facet. In both assertions the weights may be singular.
\end{cor}
\begin{proof}
For $E_8$ we again have $w_0=-1$. Apply the reduction of
Section~\ref{inequalities}. The semisimple Levi types for deletions
$1,\ldots,8$ are
\[
 D_7,\quad A_7,\quad A_6 A_1,\quad A_4 A_2 A_1,\quad
 A_4 A_3,\quad D_5 A_2,\quad E_6 A_1,\quad E_7 .
\]
Only the first deletion requires the stated assumption. For all
others the requisite saturation results were used or proved above.
The root-lattice argument in Section~\ref{inequalities} and the
equality of multiplicities at every scale give the assertion.
\end{proof}

This conclusion leaves open the case of triples of type $E_8$ for
which every regular inequality is strict, including triples lying
on walls of the dominant chamber.

\section{Computations}\label{computations}

\paragraph{A bound on the labels.}
In type $E_7$ the largest absolute entry of any $M_F$ was $304$,
and the largest coordinate of any $R_p$ was $17$. The images of
Levi generators under $M_F$ had labels at most $756$. Passing to
primitive integer vectors can only decrease these labels, and
imposing \eqref{parity} at most doubles them. Thus all generators
in Lemma~\ref{remove}, including $r$, have labels at most $1\,512$.

Every point in a subcone is a nonnegative combination of at most
$21$ independent generators. For an indecomposable point distinct
from the generators, every coefficient is less than one, since
otherwise we could subtract a generator. The resulting bound on
each label is $21\cdot1\,512=31\,752$.

\paragraph{Enumeration.}
For each regular facet orbit we recovered the three weights by
multiplying each block of the coefficient row of $2b_{\mathbf a}$
by $C/2$. We checked \eqref{facets}, the distinguished coordinates
in \eqref{facedecomp} and the maps from the Levi cones. The
subdivisions of Section~\ref{end} only affect the intermediate
counts. The list of indecomposable candidates does not depend on them.

We enumerated the cones twice. The first filter tests
\eqref{allpairs} and discards a point if it encounters a regular
equality. It may find all the required witnesses before reaching
such an equality. A separate implementation grouped points by
support after subtraction of a pairing and reproduced the second
enumeration's filter output in all $242$ groups.

After excluding all boundary points, both enumerations gave
$35\,291\,411$ strict entries, counting repetitions across groups.
Trying the permutations of $346\,110$ triples in $\Ca\cap\Lambda$
as summands left the same four distinct triples for the exhaustive
test in Calculation~\ref{answer}.

\paragraph{Certificates.}
Sorting the three weights and removing repetitions across groups after
the first filter of the second enumeration gave $33\,832\,326$ triples.
An independent checker verified a regular equality for $861\,319$
of them. The sole indecomposable strict triple occurs in row three
of the final table in Calculation~\ref{answer}.

For each of the $32\,971\,006$ triples $x$ on the decomposition list
we retained one proper summand $y$. The checker verified that $y$
and $x-y$ were nonzero and nonnegative, satisfied \eqref{parity}
and met all $396\,120$ regular inequalities. The decompositions
certify every triple on the list. Completeness of the candidate list
rests on the enumeration of the cones, which was carried out twice
with different orders of the tests for \eqref{allpairs} and the
facet equalities.

\paragraph{Multiplicities.}
We checked the four multiplicities by the second recursion of
Section~\ref{six} without the root-string stopping rule. Take $\mu$
of smallest norm and put $H(w)=(\rho,\rho-w\rho)$. In \eqref{racah},
\[
 (\xi+\rho,(1-w)(\lambda+\rho))\ \ge\ H(w),
\]
because $(\omega_i,(1-w)\omega_j)\ge0$ for all $i,j$. Thus only
$H(w)\le\|\mu\|^2/2$ can contribute. The same bound suffices in
the inner recursion since the squared norm there increases by at
least $2H(w)$. Under a length-increasing left simple reflection
$H$ strictly increases, so a bounded search in weak order is
exhaustive. For the four triples it suffices to take $H(w)\le193$,
giving the same multiplicities $11,9,6,11$.

\par\medskip
{\small\noindent\textbf{Computational materials.} The \href{https://github.com/ContinuumCoder/Exceptional-Cases-in-Geometry-and-Representation-Theory/blob/428476da95445a7a3a45b9d9714ec4524a6e12d1/computations/05/README.md}{computational supplement on GitHub} gives the $E_6$ calculation, the $E_7$ frame index, the frame containing the exceptional triple and instructions for regenerating the full certificates.\par
\smallskip\noindent\textbf{AI disclosure.} The author made substantial use of OpenAI's GPT-6.3 in developing the mathematical arguments and proofs, writing and testing the code for the computations, and drafting and revising the manuscript.\par
}


\small
\begin{thebibliography}{99}
\raggedright\setlength{\itemsep}{.38em}
\bibitem{bki} P. Belkale and J. Kiers,
Extremal rays in the Hermitian eigenvalue problem for arbitrary types,
\href{https://arxiv.org/abs/1803.03350}{arXiv:1803.03350}.
\bibitem{bk} P. Belkale and S. Kumar,
Eigenvalue problem and a new product in cohomology of flag varieties,
\emph{Invent. Math.} \textbf{166} (2006), 185--228.
\bibitem{bbo} P. Biane, P. Bougerol and N. O'Connell,
Littelmann paths and Brownian paths,
\href{https://arxiv.org/abs/math/0403171}{arXiv:math/0403171}.
\bibitem{billey} S. C. Billey,
Kostant polynomials and the cohomology ring for $G/B$,
\emph{Duke Math. J.} \textbf{96} (1999), 205--224.
\bibitem{normaliz} W. Bruns and B. Ichim,
Normaliz: algorithms for affine monoids and rational cones,
\emph{J. Algebra} \textbf{324} (2010),
\href{https://arxiv.org/abs/0910.2845}{arXiv:0910.2845}.
\bibitem{horn} A. Horn,
Eigenvalues of sums of Hermitian matrices,
\emph{Pacific J. Math.} \textbf{12} (1962), 225--241.
\bibitem{kkm} M. Kapovich, S. Kumar and J. J. Millson,
The eigencone and saturation for $\operatorname{Spin}(8)$,
\emph{Pure Appl. Math. Q.} \textbf{5} (2009), 755--780.
\bibitem{km} M. Kapovich and J. J. Millson,
Structure of the tensor product semigroup,
\emph{Asian J. Math.} \textbf{10} (2006), 493--540.
Preprint (2005), \href{https://arxiv.org/abs/math/0508186}{arXiv:math/0508186}.
\bibitem{kiers} J. Kiers,
On the saturation conjecture for $\operatorname{Spin}(2n)$,
\href{https://arxiv.org/abs/1804.09229}{arXiv:1804.09229}.
\bibitem{kly} A. A. Klyachko,
Stable bundles, representation theory and Hermitian operators,
\emph{Selecta Math. (N.S.)} \textbf{4} (1998), 419--445.
\bibitem{kt} A. Knutson and T. Tao,
The honeycomb model of $\mathrm{GL}_n(\C)$ tensor products I.
Proof of the saturation conjecture,
\emph{J. Amer. Math. Soc.} \textbf{12} (1999), 1055--1090.
\bibitem{spin} OpenAI, \emph{Tensor saturation for even spin groups},
preprint, 24 September 2026.
\bibitem{ressayre} N. Ressayre,
Geometric invariant theory and the generalized eigenvalue problem,
\emph{Invent. Math.} \textbf{180} (2010), 389--441.
\bibitem{roth} M. Roth,
Reduction rules for Littlewood--Richardson coefficients,
\emph{Int. Math. Res. Not.} (2011), 4105--4134.
\end{thebibliography}
\end{document}